\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[width=165mm,height=247mm,headheight=15pt,headsep=5mm,footskip=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx,booktabs,enumitem,microtype,fancyhdr,xcolor}
\definecolor{linkblue}{RGB}{24,63,94}
\usepackage[unicode,colorlinks,linkcolor=linkblue,citecolor=linkblue,
            urlcolor=linkblue,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Uniqueness of Smooth Stationary Einstein-Maxwell Black Holes with a Connected Bifurcate Horizon},pdfauthor={Dehao Lin}}
\newcommand{\shorttitle}{Smooth stationary black holes with a bifurcate horizon}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=3pt,topsep=5pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\D}{\mathscr D}
\newcommand{\Ae}{\mathscr A}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\Lie}{\mathcal L}
\newcommand{\R}{\mathbb R}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begin{center}\LARGE\bfseries\setlength{\baselineskip}{24pt}\@title\par
   \vspace{.5\baselineskip}%
   {\large\mdseries\@author\par}%
   {\small\mdseries School of Physics, Sun Yat-sen University\par
    \href{https://orcid.org/0009-0001-4551-8490}{ORCID 0009-0001-4551-8490}\par}%
  \end{center}}
\makeatother
\title{Uniqueness of Smooth Stationary\\Einstein--Maxwell Black Holes with a\\Connected Bifurcate Horizon}
\author{Dehao Lin}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove exterior uniqueness for a smooth stationary four-dimensional
Einstein--Maxwell black hole with a connected bifurcation sphere and a
maximal Cauchy hypersurface. A rotation into a second Maxwell field
turns the mass into a limiting electric flux. Equality in an area
comparison at the sphere then makes a nonnegative integral on
compact maximal sections tend to zero. The auxiliary magnetic field and the
zero flux of the shift control the tilt on large spheres. The sections
then converge along a sequence to a totally geodesic section of the
limiting metric, even where the stationary field is spacelike.
A weighted Bochner identity splits this section into a round cylinder.
Inverting the rotation identifies the entire exterior and Maxwell field
with a subextremal Kerr--Newman solution.
We impose no smallness condition on the electric or magnetic charge
and assume neither analyticity nor axial symmetry.
\end{abstract}

\section{Introduction and main theorem}\label{sec:intro}
The electric and magnetic charges of a stationary black hole measure two
fluxes at infinity. Even if both vanish, one must account for the local
Maxwell stress throughout the exterior. We will use a second, initially
zero Maxwell field to control that stress by a boundary integral.

For the analytic and axisymmetric theories see the survey by
Chru\'sciel, Costa and Heusler~\cite{CCH}. Lai, Li and Yu~\cite{LLY}
proved a smooth perturbative result near nonextreme Kerr--Newman.
In vacuum, Ionescu and Klainerman~\cite{IK} proved local isometry to
Kerr under additional conditions on the bifurcation sphere.
Our use of a stationary deformation, maximal sections and an area
comparison builds on the vacuum arguments of Radu~\cite{Radu} and
Huang, Li, Li and Zhu~\cite{HLLZ}. We give the geometric and analytic
steps we use below.

We work on an oriented, time-oriented, smooth four-dimensional spacetime
$(\mathcal M,g)$ of signature $(-+++)$ with a real two-form $F$ and a
stationary vector field $T$. In geometrized units the equations are
\begin{equation}\label{eq:EM}
 \begin{aligned}
 dF=d{*F}&=0,\qquad \Lie_Tg=\Lie_TF=0,\\
 R_{ab}&=2\big(F_{ac}F_b{}^c-\tfrac14g_{ab}F_{cd}F^{cd}\big).
 \end{aligned}
\end{equation}
We use $\eta\wedge *\xi=\langle\eta,\xi\rangle_g\vol_g$.
Our hypotheses are the following.

\begin{enumerate}
\item\label{hyp:end} There is an end $\Ae\simeq\R_t\times\{x\in\R^3:r=|x|>R_0\}$
on which $T=\partial_t$ is future timelike and
\[
 \begin{aligned}
 g_{00}&=-1+2M/r+O_6(r^{-2}), & g_{0i}&=O_6(r^{-2}),\\
 g_{ij}&=\delta_{ij}+O_6(r^{-1}), & F&=O_6(r^{-2}).
 \end{aligned}
\]
Here $O_k(r^{-b})$ means that $j$ spatial derivatives are $O(r^{-b-j})$
for $0\le j\le k$. We use the orientation $dt\wedge dx^1\wedge dx^2\wedge dx^3$.

\item\label{hyp:slice} The domain of outer communications
$\D=I^-(\Ae)\cap I^+(\Ae)$ is globally hyperbolic. Every $T$-orbit in
$\D$ is complete and meets a smooth spacelike hypersurface $\Sigma_0$
whose part in $\D$ is Cauchy. The hypersurface is identified with
$\{|x|>1/2\}$, in agreement with $t=0$ on the end. The portion
$\Sigma=\{|x|\ge1\}$ is maximal, that is, its mean curvature vanishes.

\item\label{hyp:horizon} The intersection
$S=\partial I^-(\Ae)\cap\partial I^+(\Ae)$ is the embedded sphere
$|x|=1$ in $\Sigma_0$. Near $S$ the two boundaries are smooth
nonexpanding null hypersurfaces, each locally of the form
$S\times(-1,1)$. They intersect transversely along $S$, and $T$ is
tangent to both.
\end{enumerate}

The electric and magnetic charges are
\[
 Q_e=\frac1{4\pi}\int_{S_r}*F,\qquad Q_m=\frac1{4\pi}\int_{S_r}F,
 \qquad q=(Q_e^2+Q_m^2)^{1/2},
\]
where the spheres are oriented toward the end.

\begin{theorem}[Exterior uniqueness]\label{thm:main}
Under hypotheses \ref{hyp:end}--\ref{hyp:horizon}, the triple
$(\D,g,F)$ is isometric to the entire exterior of a Kerr--Newman black
hole of mass $M$, charges $(Q_e,Q_m)$ and rotation parameter $a$, with
\[
 M^2>a^2+q^2,\qquad R>M+\sqrt{M^2-a^2-q^2}.
\]
The isometry identifies $T$ with the stationary field normalized at
infinity. With a choice of oriented rotation axis the angular momentum
is $J=Ma$. If $T$ vanishes identically on $S$, the solution is
Reissner--Nordstr\"om.
\end{theorem}

\subsection{How the boundary controls the exterior}

We rotate one component of the Ernst data into the auxiliary field
(\sect{sec:trans} and \sect{sec:rotation}). The parameter runs from
$s=1$, the physical metric, to $s=0$, a metric whose orbit space has an asymptotically cylindrical end.
The lapse bound on the original section gives the projective
denominator a positive real part. We verify the field equations directly
in spacetime, without dividing by the stationary norm or restricting
its zero set.

After a constant duality rotation of the original field, the two
electric fluxes divided by $4\pi$ are $sq$ and $\sqrt{1-s^2}\,M$. For $s>0$ we construct maximal graphs on compact
regions (\sect{sec:area}). A scalar Poisson test bounds the area of
the bifurcation sphere below by $4\pi$ times the sum of the squares
of these two numbers. Focusing from a moving outer sphere gives the
matching upper bound $4\pi M^2$ at $s=0$. Equality fixes the limiting
flux densities pointwise on the bifurcation sphere.

The normal derivative of the lapse at a zero of $T$ equals its
mean over the sphere. At this point the field equations relate the
derivative to the flux densities, giving the boundary cancellation in
\sect{sec:flux}. The resulting integral forces the second fundamental
form, the first Maxwell field and the magnetic part of the second to
vanish in a weighted mean.

To bound the lapse on compact sets as $s$ tends to zero, we consider
the last sphere where its normalized maximum reaches a linear bound.
There the magnetic estimate forces a limiting graph to be radial,
and zero shift flux rules out excess tilt (\sect{sec:limit}).
The remaining electric field is the gradient of a harmonic function.
Its weighted Bochner identity and the inverse transformation
(\sect{sec:recovery}) give the conclusion for all charges and rotations.

\subsection{The stationary section}
We first identify $\Sigma_0\cap\D$ with $\Sigma^\circ$. A finite boundary
point of this intersection in $\Sigma_0$ can only belong to $S$. Indeed,
at a point of $I^+(\Ae)\cap\partial I^-(\Ae)$ a short timelike arc
approaching the point from the past lies in $\D$. Extend the arc to the
past to obtain an inextendible timelike curve in $\D$. Its intersection
with the Cauchy surface is chronologically before the boundary point and
hence before some nearby exterior points of the same surface. This
contradicts achronality, since causal segments between points of $\D$
remain in $\D$. The other boundary is treated by reversing time.
The exterior is connected by its definition and connectedness of the
end, so its Cauchy surface is connected. This proves the assertion.

Let $n$ be the future unit normal to $\Sigma$, $h$ its induced metric,
$k(A,B)=g(\nabla_A n,B)$ and $\nu$ the unit normal to $S$ in $\Sigma$
pointing toward infinity. Write $T=Nn+Z$. Stationary variation of
the mean curvature gives
\begin{equation}\label{eq:lapse}
 \Delta_h N=(|k|^2+\Ric_g(n,n))N,\qquad
 N|_S=0,\qquad N\longrightarrow1.
\end{equation}
The maximum principle and Hopf lemma yield $0<N<1$ in the interior
and $\partial_\nu N>0$ on $S$. Every crossing of the Cauchy surface
by a $T$-orbit is transverse and goes from its past to its future.
These are the two sides of the surface in $\D$, so each orbit crosses
only once. With $t$ the flow parameter measured from $\Sigma^\circ$,
agreeing with the given time on the end, we obtain
\begin{equation}\label{eq:product}
 \D\simeq\R\times\Sigma^\circ,\qquad f=-g(T,T)=N^2-|Z|_h^2<1 .
\end{equation}
In particular $\D$ is simply connected. Rotate $F+i*F$ by a constant
phase to arrange $(Q_e,Q_m)=(q,0)$. We undo this rotation at the end.
When $q=0$ we take the identity phase. We shall need only $M>0$.
Indeed $N=1-M/r+O_1(r^{-2})$ at infinity, so \eqref{eq:lapse} gives
\[
 4\pi M=\int_S\partial_\nu N\,d\mu+
           \int_\Sigma N(|k|^2+\Ric_g(n,n))\,d\vol_h>0 .
\]

\subsection{The stationary action at the sphere}\label{sec:sym}

Write $Y_S=T|_S$ and let $P_t$ be its isometric flow on $S$. Since
$Y_S$ preserves area, $\iota_{Y_S}d\mu$ is closed and hence exact.
An extremum of a primitive gives a zero $p_*$ of $Y_S$. If $Y_S$
is nontrivial its derivative there is a nonzero skew map, since the
value and differential determine an isometry on a connected manifold.
One turn at $p_*$ gives a period $P>0$. For $Y_S=0$ take any $P>0$.

Take smooth future and past outward null normals $L_+,L_-$ with
$g(L_+,L_-)=1/2$. At the sphere the differential of the stationary
flow maps them to their values at $P_t y$ times $a_t(y),a_t(y)^{-1}$
respectively, with $a_t>0$. For each finite time the flow exists as
a germ along the compact invariant sphere. In the normal exponential
map its action is precisely the lifted linear action. At $p_*$ the
infinitesimal boost has coefficient
\[
 \kappa_H=g(\nabla_nT,\nu)=\partial_\nu N>0 .
\]
The return at time $P$ fixes $S$ pointwise, so its differential
commutes with spacetime parallel transport along paths in $S$.
Thus $a_P=e^{\kappa_H P}$ everywhere by continuity. The fixed
subspace is exactly $TS$ and is parallel along $S$, making $S$
totally geodesic.
For $b_*(y)=P^{-1}\int_0^P\log a_t(y)\,dt$ the cocycle law gives
$b_*(P_t y)-b_*(y)=\kappa_H t-\log a_t(y)$. Rescaling $L_\pm$ by
$e^{\mp b_*}$ makes the factors $e^{\pm\kappa_H t}$.

In the resulting orthonormal frame $L_+-L_-,L_++L_-$ write the normal
exponential coordinates of the exterior wedge as
\begin{equation}\label{eq:boost}
 (x^0,x^1)=\rho\big(\sinh(\kappa_H z),\cosh(\kappa_H z)\big),
 \qquad T=\partial_z+Y_S .
\end{equation}
The bounding axes are the null sheets, by their orthogonal geodesic
generators. Any smooth spacelike slice through $S$ on this side is
locally a graph $z=b(\rho,y)$ smooth to $\rho=0$. Indeed
$x^0=x^1 b_0(x^1,y)$ with $|b_0(0,y)|<1$, and
$\rho=x^1\sqrt{1-b_0^2}$ is smoothly invertible. Projection along $T$
onto $z=0$ has angular map $y\mapsto P_{-b(\rho,y)}y$ and Jacobian
$1-Y_S b$ relative to the sphere measure. The lapse of $T$ on such a
graph satisfies
\begin{equation}\label{eq:face}
 \lim_{\rho\downarrow0}N/\rho=\kappa_H(1-Y_S b(0,y)),
\end{equation}
since the timelike norm of $d(z-b)$ is asymptotic to
$1/(\kappa_H\rho)$. For the original slice Hopf gives a positive
Jacobian at the face, hence also for small $\rho$. Whenever
$1-Y_S b>0$, the angular map has a smooth inverse. Given the image
$y'$, solve $t-b(\rho,P_t y')=0$ and set $y=P_t y'$. The left side
has positive derivative and $b$ is bounded, so there is exactly one
root, smooth in $\rho,y'$. Thus $z=0$ parametrizes a genuine
collar in the orbit space. Completeness in \eqref{eq:product} extends
\eqref{eq:boost} by stationary translation to all real $z$ there.
Only bounded ranges of $z$ need lie in the original exponential chart.

\section{The potentials and the rotation}\label{sec:trans}

Put
\[
 t_0=T^\flat,\qquad \F=F+i*F,\qquad
 K_{\rm c}=dt_0+i*dt_0,\qquad \omega=\iota_T*dt_0 .
\]
Our convention for self-duality is $*S=-iS$. Cartan's formula gives
a potential $d\Phi=\iota_T\F$. The Killing and Einstein equations give
\begin{equation}\label{eq:closedidentity}
 d{*dt_0}=2*R(T,\cdot),\qquad
 (\iota_T\overline{\F})\wedge\F=i*R(T,\cdot).
\end{equation}
Indeed $\nabla^a(dt_0)_{ab}=-2R_{bc}T^c$. For the second formula
take $T=e_0$ in an oriented orthonormal frame. With $E_i=F_{0i}$
and $B_i=(*F)_{0i}$,
\[
 \F=e^0\wedge(E+iB)-i*_3(E+iB),\qquad
 R_{00}=|E|^2+|B|^2,\quad R_{0i}=2(E\times B)_i .
\]
Linearity in $T$ gives the identity for arbitrary $T$. Thus
\begin{equation}\label{eq:H}
 \begin{aligned}
 H&=K_{\rm c}-2\bar\Phi\F,\qquad dH=0,\\
 d\E&=\iota_TH=df+i\omega-2\bar\Phi\,d\Phi,\qquad
 \E=f-|\Phi|^2+i\psi .
 \end{aligned}
\end{equation}
Here $\iota_Tdt_0=df$. Both potentials are invariant and global on
$\D$ by \eqref{eq:product}. Choose $\E\to1$ and $\Phi\to0$ at infinity.
Put $U=(1-\E)/2$ and $W=1-U$. Rotate the pair $(0,W)$ into
$(-a_s W,sW)$, with $a_s=\sqrt{1-s^2}$ and $0\le s\le1$. Set
\begin{equation}\label{eq:aux}
 \begin{aligned}
 V&=(\Phi,-a_s W),& L&=(\F,-a_s H/2),\\
 \chi_s&=U+sW,& C_s&=(s-1)H/2 .
 \end{aligned}
\end{equation}
The forms $L_j,C_s$ are closed and self-dual with contractions
$dV_j,d\chi_s$ against $T$. In particular, for
\begin{equation}\label{eq:primitive}
 D_s=|\chi_s|^2,\qquad \Theta_s=2\re(\bar\chi_s C_s)
\end{equation}
we have $d\Theta_s=\iota_T(\bar C_s\wedge C_s)=0$ by orthogonality
of the Hodge eigenspaces, and $\iota_T\Theta_s=dD_s$.

\section{Realizing the rotation in spacetime}\label{sec:rotation}

\subsection{Asymptotic data and the denominator}

Use the normalized one-field potentials. Closure and the asymptotic
hypotheses give
\[
 \Phi=O_6(r^{-1}),\quad \im\E=O_6(r^{-2}),\quad
 U=M/r+O_6(r^{-2}).
\]
Indeed one integrates $d\Phi=\iota_T\F$ first, then the twist and
the term $\bar\Phi\,d\Phi$, both $O_5(r^{-3})$, in \eqref{eq:H}.
Integrating the closed two-forms over spheres oriented toward the end gives
\begin{equation}\label{eq:flux}
 \int_S\F=4\pi i q,\qquad \int_S H=-8\pi i M .
\end{equation}
Indeed $(dt_0)_{tr}=2M/r^2+O(r^{-3})$ and the integral of
$\bar\Phi\F$ tends to zero.

Since $f=1-2\re U+|\Phi|^2$, the rotation in \eqref{eq:aux} has
the property
\begin{equation}\label{eq:positive}
 2\re\chi_s=1+s-(1-s)f+(1-s)|\Phi|^2>0 .
\end{equation}
The inequality follows from \eqref{eq:product} in the interior and from
$f\le0$ on $S$. It holds at every finite exterior point, including
$s=0$, and gives a common regular collar of $S$. At the chosen zero
$p_*$ of $T|_S$ set $k_s=D_s(p_*)\ge(1+s)^2/4$.

\subsection{An invariant primitive}\label{sec:primitive}

We need a stationary one-form $w_s$ with
$dw_s=\Theta_s$ and $w_s(T)=k_s-D_s$. It must annihilate the normal
plane at $S$ and have a decaying spatial part at infinity. We first
construct a primitive on the slice using only rotations at fixed
radius, so that matching the normal data near $S$ will leave the
decay unchanged.

In the given coordinates on $\Sigma$ put $R_v=(R^3_{v\alpha} R^2_{v\beta} R^3_{v\gamma})^{-1}$,
where $R^j$ rotates $x$ about axis $j$. Average over independent uniform
$\alpha,\gamma\in[0,2\pi]$ and $\cos\beta\in[-1,1]$, $0\le\beta\le\pi$.
The last column of $R_1^{-1}$ is uniform on the sphere and the first
conditionally uniform on its orthogonal circle. Thus left rotations
preserve this frame distribution. For any smooth closed two-form $\Omega$
with zero integral on each coordinate sphere, $\langle R_1^*\Omega\rangle$ is
therefore rotation invariant and zero. Its mixed radial part vanishes
by isotropy and its tangential part by the zero integral. Hence
Cartan's formula gives
\[
 \mathcal P\Omega=-\left\langle\int_0^1 R_v^*(\iota_{X_v}\Omega)\,dv
                   \right\rangle,\quad
 X_v(x)=\dot R_v R_v^{-1}x,\qquad d\mathcal P\Omega=\Omega .
\]
The compact parameter integral preserves smoothness up to $S$ and
uses only values at the same radius. It sends $O_k(r^{-m})$ to
$O_k(r^{1-m})$ since the generators are linear with bounded coefficients.

Extend the invariant potentials to a normal tube by integrating their
closed differentials, matching constants on the connected exterior
wedge. Invariance follows by contraction with $T$. For
$\Theta_s^\Sigma=\Theta_s|_\Sigma$ we have
\begin{equation}\label{eq:farprimitive}
 \Theta_s^\Sigma=sO_5(r^{-3})+O_5(r^{-4}),\qquad
 \mathcal P\Theta_s^\Sigma=sO_5(r^{-2})+O_5(r^{-3}).
\end{equation}
Indeed $\re H_{ij}=O_5(r^{-3})$, $\im H_{ij}=O_5(r^{-2})$ and
$\im\chi_s=O_6(r^{-2})$ give the first bound. Thus by closure
each sphere integral vanishes. Average $(\mathcal P\Theta_s^\Sigma)|_S$ under $P_t$
to obtain an invariant primitive $b_s$ on $S$. With $\pi$ the normal projection,
$\delta_u$ the fiber dilation and $\mathcal R$ the fiber radial field,
the homotopy formula gives a primitive in the tube,
\begin{equation}\label{eq:tube}
 w_s=\pi^*b_s+\int_0^1u^{-1}\delta_u^*(\iota_{\mathcal R}\Theta_s)\,du .
\end{equation}
It is invariant since dilation commutes with the lifted action, and it
annihilates the normal plane at $S$. Cartan's formula makes
$w_s(T)+D_s$ constant. Evaluation at $p_*$ gives $k_s$ and in particular
the same normalization at every zero of $T|_S$.

Let $\gamma_s$ be \eqref{eq:tube} restricted to $\Sigma$ with a fixed
cutoff in the tube equal to one near $S$. On \eqref{eq:product} set
\[
 w_s=(k_s-D_s)dt+w_{s,\mathrm{sp}},\qquad
 w_{s,\mathrm{sp}}=\gamma_s+\mathcal P(\Theta_s^\Sigma-d\gamma_s).
\]
The residual has zero sphere integrals by Stokes, and $dw_s=\Theta_s$
by $\iota_T\Theta_s=dD_s$. Near $S$ the residual vanishes, so the
prescriptions agree on $\Sigma$ and on $T$, hence by invariance
throughout a smaller exterior wedge.
Indeed the stationary segment to $\Sigma$ stays in a rectangular tube since
each null coordinate varies monotonically and the slice has bounded
boost height by \sect{sec:sym}. At infinity
$w_{s,\mathrm{sp}}=\mathcal P\Theta_s^\Sigma$. All choices are linear in the
polynomial data, with $w_1=0$.

\subsection{Two Maxwell fields}

Suppress $s$ on $\chi,C,D,w,a$ from \eqref{eq:aux}--\eqref{eq:tube}.
Thus $dw=\Theta_s$ and $w(T)=k_s-D$. Use pointwise pullback in
\begin{equation}\label{eq:action}
 A_s=I+D^{-1}T\otimes w,\quad A_s^{-1}=I-k_s^{-1}T\otimes w,\quad
 g_s=D A_s^*g,\quad Y=T/k_s .
\end{equation}
In particular $\det A_s=k_s/D>0$ and $-g_s(Y,Y)=f/D$.
Declare $V_0$ future timelike for $g_s$ if $A_s V_0$ is future
timelike for $g$. This agrees with the given time orientation at $s=1$
and makes $T$ future timelike on the end. All the data are stationary.
Put $G=C/\chi$ and $Z_j=L_j-V_jG$. Since $\chi+(1-s)W=1$,
\begin{equation}\label{eq:Fs}
 \begin{aligned}
 \F_{1s}&=\bar\chi A_s^* Z_1
       =\frac{\bar\chi}{\chi}A_s^*
           \left(\chi\F+\frac{1-s}{2}\Phi H\right),\\
 \F_{2s}&=\bar\chi A_s^* Z_2
       =-\frac{a\bar\chi}{2\chi}A_s^* H .
 \end{aligned}
\end{equation}
They are self-dual for $g_s$ by conformal invariance of the star on
two-forms. Write $\phi_j=V_j/\chi$. Since $\iota_T Z_j=\chi\,d\phi_j$
and $A_sY=T/D$, we have $\iota_Y\F_{js}=d\phi_j$ and
\[
 \F_{js}=\bar\chi Z_j+w\wedge d\phi_j,\qquad
 d\F_{js}=d\bar\chi\wedge Z_j+\chi\bar C\wedge d\phi_j
         =\iota_T(\bar C\wedge Z_j)=0 .
\]

Define the shifted potentials for $aY$ by
\[
 Q=(a\phi_1,a\phi_2-s)=(a\Phi/\chi,1-(1+s)/\chi).
\]
For $y=Y^{\flat_s}=t_0-fw/D$, we claim
\begin{equation}\label{eq:Kchange}
 a(dy+i*_sdy)=a A_s^*(K_{\rm c}-2fG)
             =2\sum_{j=1}^2\bar Q_j\F_{js}.
\end{equation}
Indeed $2\re G=dw/D$. Using $A_s^*\Xi=\Xi+D^{-1}w\wedge\iota_T\Xi$
on forms, the real part of $A_s^*(K_{\rm c}-2fG)$ is
$dt_0-f\,dw/D+w\wedge d(f/D)=dy$. Self-duality gives the first
equality. For the second, \eqref{eq:Fs} gives
\[
 2\sum_j\bar Q_j\F_{js}
 =a A_s^*\left(2\bar\Phi\F+
 \frac{1+s-\bar\chi+(1-s)|\Phi|^2}{\chi}\,H\right).
\]
The numerator is $\chi+(1-s)f$. Now use $H=K_{\rm c}-2\bar\Phi\F$
and $G=(s-1)H/(2\chi)$.

\subsection{Variation of the Einstein equation}

We show that the Ricci tensor and the two-field source have the
same derivative after pullback by $A_s^{-1}$. Differentiate in the
rotation angle, $s=\cos\vartheta$, $a=\sin\vartheta$. Write
\[
 \alpha=\dot D/D,\quad \zeta=\dot w-\alpha w,\qquad
 \mathsf M=A_s^{-1}\dot A_s=Y\otimes\zeta .
\]
For covariant tensors put $\partial^\circ R=\dot R-\mathsf M\cdot R$, where
$\mathsf M\cdot R$ sums over applying $\mathsf M$ in one slot. Thus
$\partial^\circ(A_s^*R)=A_s^*\dot R$ and
$\partial^\circ g_s=\alpha g_s$. The form $\zeta$ is invariant and
$\alpha+\zeta(Y)=\dot k_s/k_s$ is constant on spacetime.
Since $\iota_T(dw/D)=d\log D$ and
$\dot G=-aH/(2\chi^2)=Z_2/\chi$, we get
\begin{equation}\label{eq:anglefield}
 B=d\zeta=D\,\partial_\vartheta(dw/D)+w\wedge d\alpha
   =A_s^*\big(2D\re\dot G\big)=2\re\F_{2s}.
\end{equation}
In particular $B$ is co-closed for $g_s$.

In this calculation take the connection, star and contractions for
$g_s$. Write $k=dy$, $k:B=k_{ij}B^{ij}$, using symmetrization
with factor $1/2$. We show
\begin{equation}\label{eq:ric-change}
 (\partial^\circ\Ric_{g_s})_{bc}
 =-k_{(b|i|}B_{c)}{}^i+\tfrac14(k:B)(g_s)_{bc}.
\end{equation}
For any metric variation, the connection variation $J$ gives
$\dot{\Ric}_{bc}=\nabla_i J^i{}_{bc}-\nabla_b J^i{}_{ic}$.
The part of $J$ from
$y\otimes\zeta+\zeta\otimes y$ in $\dot g_s$ is
\[
 \mathsf C^i{}_{bc}=Y^i \mathsf S_{bc}+(\nabla_bY^i)\zeta_c+(\nabla_cY^i)\zeta_b
       +\tfrac12(y_c B_b{}^i+y_b B_c{}^i),\qquad \mathsf S_{bc}=\nabla_{(b}\zeta_{c)} .
\]
This follows by differentiating metric compatibility and using the
Killing equation. The part from $\alpha g_s$ is
$(\delta^i_b\alpha_c+\delta^i_c\alpha_b-(g_s)_{bc}\alpha^i)/2$
with $\alpha_c=\partial_c\alpha$. The trace $\mathsf C^i{}_{ic}=\partial_c(\zeta(Y))=-\partial_c\alpha$
makes $-\nabla_b \mathsf C^i{}_{ic}$ cancel the Hessian in the conformal
variation $-\nabla_b\nabla_c\alpha-\tfrac12(\Delta\alpha)(g_s)_{bc}$.
Here $\Delta$ denotes the metric trace of the Hessian. In
$\nabla_i \mathsf C^i{}_{bc}$, the terms with
$\nabla_i\nabla_bY^i=\Ric_{bd}Y^d$ and its partner give $\mathsf M\cdot\Ric$.
Split $\nabla_i\zeta_c=\mathsf S_{ic}+B_{ic}/2$. The terms in
$\mathsf S$ sum to $(\Lie_Y\mathsf S)_{bc}=0$ by stationarity.
Since $\nabla_iB_b{}^i=0$, the rest is
\[
 \tfrac12\big[(\nabla_bY^i)B_{ic}+(\nabla_i y_c)B_b{}^i
               +(b\leftrightarrow c)\big]=-k_{(b|i|}B_{c)}{}^i .
\]
Finally $d\alpha=\iota_Y B$ gives $\Delta\alpha=-k:B/2$, as required.

For self-dual forms use the real pairing
$\mathscr R(P,L)_{bc}=\re(P_{bi}\overline{L}_c{}^i)$.
It is symmetric in $P,L$, and $\mathscr R(P,P)$ is the Einstein source
of $\re P$. Indeed
$(*u)_{bi}(*v)_c{}^i=v_{bi}u_c{}^i-\tfrac12(u:v)(g_s)_{bc}$
by contraction of the volume forms. Thus the right side of \eqref{eq:ric-change} is
$-\mathscr R(k+i*k,\F_{2s})$. Put $\widehat H=(\bar\chi/\chi)A_s^*H$,
so $\F_{2s}=-a\widehat H/2$. Using $s\chi+a^2W=1+s-\chi$,
differentiation on $0\le\vartheta\le\pi/2$ gives
\[
 \dot Z_j=Q_jH/(2\chi),\qquad
 \partial^\circ\F_{js}=(\dot{\bar\chi}/\bar\chi)\F_{js}+Q_j\widehat H/2 .
\]
In each square $2\re(\dot{\bar\chi}/\bar\chi)=\alpha$ cancels the inverse
metric contribution. Moving a scalar to the other slot conjugates it,
so \eqref{eq:Kchange} gives
\[
 \partial^\circ\sum_j\mathscr R(\F_{js},\F_{js})
 =\mathscr R\left(\sum_j\bar Q_j\F_{js},\widehat H\right)
 =-\mathscr R(k+i*k,\F_{2s}).
\]
The difference between Ricci and the source has zero $\partial^\circ$
derivative. Its pullback by $A_s^{-1}$ is therefore constant and vanishes
at $s=1$, where $g_1=g$ and the fields are $(\F,0)$. This proves the
field equations also at zeros of $T$ and on any open set where $f=0$.

\subsection{Flux, area and a common collar}

For $s>0$ the normalized
coordinates $x_s=sx$ and $t_s=(k_s/s)t$ exhibit an asymptotically flat
end. For fixed $s>0$, $\chi_s=s+O_s(r^{-1})$ and
$w_{s,\mathrm{sp}}=O_s(r^{-2})$. Hence in the original Cartesian
components on the slice, \eqref{eq:Fs} gives
\[
 (\F_{1s},\F_{2s})|_\Sigma
   =(s\F,-a_s H/2)|_\Sigma+O_s(r^{-3}).
\]
Flux conservation and \eqref{eq:flux} give
\begin{equation}\label{eq:transflux}
 (4\pi)^{-1}\int_S(\F_{1s},\F_{2s})=i(sq,a_sM).
\end{equation}
The metrics start at $g_1=g$ and extend smoothly in $s$ at finite points.
The forms depend smoothly on the rotation angle, so \eqref{eq:transflux}
passes to $s=0$ on the compact sphere.

On $S$, $A_s$ acts as the identity on normals and has tangential
determinant $k_s/D_s$. Thus the two planes remain orthogonal, the normal
metric scales by $D_s$, and
\begin{equation}\label{eq:areaS}
 d\mu_s=k_s\,d\mu .
\end{equation}
The stationary return at time $P$ fixes the tangent plane pointwise
and multiplies the two normal null lines by $e^{\pm\kappa_HP}$.
It preserves the transformed metric and fields, so the normal-valued
second fundamental form of $S$ and all mixed normal--tangential
components of the two fields vanish there.

For every $s$ keep the original exponential map of \sect{sec:sym}.
In its normal fibers use the coordinates
$\sqrt{D_s(y)}\,(x^0,x^1)$, with $D_s$ evaluated on $S$, and
again denote them by $(x^0,x^1)$. The coordinate frame is now
$g_s$-orthonormal in the normal plane at $S$. Since $Y_S D_s=0$,
\eqref{eq:boost} still holds with the same $z$ and with $\rho$
rescaled by the same factor. This simply reparametrizes the balanced
cut $z=0$ and its orbit collar, uniformly in $s$. The conormal
calculation giving \eqref{eq:face} uses only the metric at the face
and therefore applies unchanged. On the balanced cut,
$\partial_z=\kappa_H\rho\,\partial_{x^0}$ is future timelike for
small $\rho>0$, hence also on its stationary translates since it
commutes with $T$.

\section{Maximal sections and a sharp area comparison}\label{sec:area}

We prove the two estimates
\begin{equation}\label{eq:targetarea}
 |S|_{g_0}\le4\pi M^2,\qquad
 |S|_{g_s}\ge4\pi\{s^2q^2+(1-s^2)M^2\}\quad(0<s\le1).
\end{equation}
The first uses an outer sphere whose original radius diverges as
$s\downarrow0$. The second uses stability at a fixed positive $s$.
For these area estimates we pass to the limit only on the sphere. The compactness argument follows the geometric method of
\cite[Section 5 and Appendices A.3 and B]{Radu} and \cite[Section 3]{HLLZ}.
We first give the local estimate that turns angle bounds into
smooth compactness.

\subsection{Local estimates on maximal graphs}\label{sec:regularity}

Consider individually smooth maximal graphs $z=u(x)$ of bounded height
with uniformly future timelike vertical, bounded unit normals $n$
in the chart and uniform $C^3$ bounds on the ambient metric $g$ and
its inverse. We work
in interior balls or half-balls in these collar charts at $S$, where
$z=x^0$, $x^1\ge0$ and $u=0$ on the plane. Write $h,K$ for the induced
metric and second fundamental form. The conormal $dz-du$ is
$-g(n,\cdot)/a$ with $a=-g(n,\partial_z)$ bounded away from zero.
Thus $Du$ is bounded, as are $h$ and $h^{ij}=g^{ij}+n^in^j$.

Write $R_{abcd}=h(R(e_a,e_b)e_d,e_c)$ in an orthonormal frame and
use bars for ambient objects. Gauss and Codazzi give
\[
 R_{ki\ell j}=\bar R_{ki\ell j}-K_{ij}K_{k\ell}+K_{kj}K_{i\ell},
 \qquad \nabla_k K_{ij}-\nabla_i K_{kj}=\bar R_{kijn}.
\]
Apply $\nabla_k$ and sum in the second identity. The derivative of
the curvature term is $O(1+|K|)$ since the frame acquires normal
terms of size $O(|K|)$. The same bound holds for
$\nabla_i\nabla_k K_{kj}$ by contracted Codazzi and $\tr K=0$.
Thus commuting derivatives gives
\[
 \Delta K_{ij}
 =-R_{ki\ell k}K_{\ell j}-R_{ki\ell j}K_{k\ell}+O(1+|K|)
 =|K|^2 K_{ij}+O(1+|K|),
\]
as the two matrix cubes cancel. Hence $Q=|K|^2$ satisfies
$\Delta Q\ge Q^2-C$.

At $S$ let $\nu$ be the unit normal pointing into the graph and
$e_A$ tangential to $S$. Total geodesicity in spacetime gives
$K_{AB}=0$ and $\nabla_A\nu=0$, so also $K_{\nu\nu}=0$ by maximality.
Moreover $\bar R_{\nu A\nu n}=0$. In the null basis of the normal
plane the stationary return of \sect{sec:sym} multiplies each such
component by $e^{m\kappa_H P}$ with $m$ odd, yet preserves the curvature.
Therefore
\[
 \partial_\nu Q=4\sum_A K_{\nu A}
       \big((\nabla_A K)_{\nu\nu}+\bar R_{\nu A\nu n}\big)=0 .
\]

Take a smooth spatial cutoff $0\le\chi\le1$ equal to one on a smaller
ball and supported away from the outer rim of the chart. In a face chart center
it on the plane and take it radial, so $\partial_\nu\chi=0$ since
$\nu$ lies in the spacetime normal plane of $S$.
Then $|d\chi|+|\Delta\chi|\le C$ on the graph by the angle bound and
maximality, which gives the tangential trace of the ambient Hessian.
At a positive maximum of $\chi^2 Q$ the gradient vanishes and the
Laplacian is nonpositive even at the face by the zero normal derivative
and the one-sided second derivative test. Hence
\[
 0\ge\chi^2(Q^2-C)+2\chi Q\Delta\chi-6Q|d\chi|^2 ,
\]
bounding $\chi^2 Q$. In graph coordinates
$K_{ij}=a u_{ij}+B_{ij}(x,u,Du)$ with $B$ bounded by the metric and
its first derivatives. Thus $D^2u$ is bounded. The equation
$h^{ij}K_{ij}=0$ now has uniformly H\"older coefficients and source.
Interior and zero-Dirichlet Schauder estimates give uniform
$C^{2,\alpha}$ bounds on smaller charts, $0<\alpha<1$.
Interior or tangential differentiation and solving for the pure
normal derivatives give higher bounds as permitted by the metric.
Starting at $C^{2,\alpha}$ one can first use difference quotients,
which preserve zero data in tangential directions.
Here and below we use classical linear Dirichlet theory, maximum
principles and Schauder estimates as in \cite[Chapters 3 and 6]{GT}
and \cite[Lecture 12, pp.~126--127 and 134--135]{Simon}.

\subsection{Continuation on compact regions}

\begin{proposition}\label{prop:max}
For each $0<s\le1$ and every sufficiently large radius $R$ there
is a smooth spacelike maximal section $\Sigma_s$ from $S$ to $r=R$.
It is a graph $t=u_s(x)$ along $T$ over $1<r\le R$, with $t=0$ on
the outer sphere and lapse $0<N_s=-g_s(n_s,T)\le 2k_s/s$ off $S$.
For fixed $0<\alpha<1$ and $0<\epsilon<1$ these graphs can be chosen
for $s\in[\epsilon,1]$ and $R\ge R_{\epsilon,\alpha}$ with
\[
 U_R(y)=\frac{k_s u_s(Ry)}{s^2R},\qquad
 \|U_R\|_{C^{2,\alpha}(1/2\le |y|\le1)}
      \le C_{\epsilon,\alpha}(sR)^{-1/2}.
\]
\end{proposition}

We suppress $R$ in the notation $\Sigma_s,u_s$.
Fix $0<\epsilon<1$. For a sufficiently large original radius $R$,
call $s\in[\epsilon,1]$ admissible if there is a smooth spacelike
maximal graph along $T$ from $S$ to $r=R$ with $t=0$ on the outer sphere.
Require also
$\|U_R\|_{C^2}<1/2$ on $1/2\le|y|\le1$, $y=x/R$,
using Euclidean derivative norms. Thus $U_R$ is the graph height
$t_s$ divided by $sR$. The original height vanishes there,
so $1$ is admissible. Denote the induced metric, second fundamental form
and future normal by $h_s,k_s^{\rm II},n_s$. For $N_s=-g_s(n_s,T)$,
\begin{equation}\label{eq:lapses}
 \Delta_{h_s}N_s=(|k_s^{\rm II}|^2+\Ric_s(n_s,n_s))N_s,
 \qquad N_s|_S=0,\qquad N_s>0\quad\text{in the interior}.
\end{equation}
Indeed the two Maxwell energies contribute nonnegatively and $T$ is
future timelike at the outer sphere. The translates of the graph
are the leaves of the temporal function $v_s=t-u_s(x)$
with squared gradient $-N_s^{-2}$.

\paragraph{Openness.}
Use small graphs of zero boundary value along a smooth future timelike
field equal to $n_s$ on the core and $T$ on $R/2\le r\le R$. Mean
curvature is smooth from the open spacelike set in $C^{2,\alpha}$ into
$C^{0,\alpha}$, with derivative the operator in \eqref{eq:lapses}
with the right side subtracted, acting on normal speeds. Conversion
to normal speed multiplies by a smooth positive function. This gives
a Dirichlet isomorphism by the nonnegative potential.
The implicit function theorem and elliptic regularity give nearby
smooth solutions. At $S$ their transverse derivatives still point into
the spacelike wedge by $C^1$ closeness. The lapse is positive as above,
so stationary projection is a local diffeomorphism. At $S$ it extends
in the collar by \eqref{eq:face} and Hopf, and at the outer boundary
we shift only time on a collar. The rest stays away from that boundary
by compactness and closeness. Thus projection is a local diffeomorphism
up to both boundaries. By compactness the number of preimages is locally
constant, hence one on the connected base as on the outer sphere.
The strict $C^2$ bound persists by continuity on the fixed annulus.

\paragraph{Lapse at the outer sphere.}
In stationary end coordinates with time $z$ a positive constant multiple of $t$,
write $g_s=-\lambda(dz+\vartheta)^2+G$ and the graph as $z=u$.
Put $V=\sqrt\lambda(du+\vartheta)$ and $w=(1-|V|_G^2)^{-1/2}$.
Restricting the metric and normalizing the conormal $dz-du$ give
\begin{equation}\label{eq:graph}
 \begin{aligned}
 h_s&=G-V^2,& d\vol_{h_s}&=w^{-1}d\vol_G,\\
 \partial_z&=\sqrt\lambda\,w n_s+\bar X,&
 \bar X^\flat&=-\lambda(du+\vartheta).
 \end{aligned}
\end{equation}
The shift $\bar X$ extends over the graph as the tangent projection
of the same multiple of $T$. It has zero flux through every enclosing
sphere since it is tangent to $S$ and divergence free by stationarity
and maximality.

Take $z=t_s$, $r_s=|x_s|$, $L=sR$, and write $\ell=(s/k_s)N_s=\sqrt\lambda\,w$
for the normalized lapse. By \eqref{eq:farprimitive} and \eqref{eq:action},
$\lambda=1+O_5(r_s^{-1})$, $G_{ij}=\delta_{ij}+O_5(r_s^{-1})$ and
$\vartheta_i=O_5(r_s^{-2})$, uniformly for $s\ge\epsilon$.
At $r_s=L$ let $n_*$ be the future normal to $t_s=0$ and $m$ the
outward sphere normal in that slice. Since the graph has zero outer
data, its future normal and outward conormal vector are
\[
 n_s=c n_*+\delta m,\qquad \nu=\delta n_*+c m,\qquad c^2-\delta^2=1,\quad c>0 .
\]
The scaled $C^2$ condition gives bounded $c,\delta$ and
$|K|=O(L^{-1})$ for $K=k_s^{\rm II}$ there.
Write $\partial_{t_s}=A n_*+Z$ with $A=1+O(L^{-1})$ and
$Z$ spatial of order $O_1(L^{-2})$. On $t_s=0$ stationarity gives
$2A K_*=-\Lie_Z h_*$ for its induced data, so $K_*=O(L^{-3})$.
The sphere trace of $\nabla m$ is $2/L+O(L^{-2})$ by the end bounds.
Taking the sphere trace of $\nabla n_s$ and using maximality gives
\[
 K(\nu,\nu)=-\tr_{S_L}K=-\delta(2/L+O(L^{-2}))+O(L^{-3}),
 \qquad h_s(\bar X,\nu)=-A\delta+O(L^{-2}),
\]
where $S_L$ denotes this outer sphere. The sphere component of
$\bar X$ is that of $Z$, so it contributes only $O(L^{-3})$
to $K(\bar X,\nu)$. Multiplying the two normal terms gives
\begin{equation}\label{eq:rim}
 K(\bar X,\nu)=(2/L+O(L^{-2}))\delta^2+O(L^{-3}) .
\end{equation}
By \eqref{eq:lapses} the maximum of $\ell$ occurs on $S_L$. There,
at a maximum,
\[
 0\le\partial_\nu\ell
 =-g_s(n_s,\nabla_\nu\partial_{t_s})-K(\bar X,\nu)
 =O(L^{-2})-K(\bar X,\nu).
\]
Hence $\delta^2=O(L^{-1})$ at this point. Since $\ell=Ac+O(L^{-2})$
there, $\ell\le1+C/L$ throughout. On the end $w=\ell/\sqrt\lambda$
now gives $|Du|\le C r_s^{-1/2}$.

Scale space and time by $L$ and the pulled-back metric by $L^{-2}$.
On $1/4\le|y|\le1$ the metric is Minkowski up to $O_{C^3}(L^{-1})$.
The scaled height $U_R(y)=u(Ly)/L$ is $O_{C^1}(L^{-1/2})$ by the
zero outer data. Near $|y|=1/2$ the bounded normals give bounded
$D^2U_R$ by \sect{sec:regularity}, and the trial condition does so
through the outer boundary. Thus $h^{ij}(a \partial_{ij}U_R+B_{ij})=0$ is
uniformly elliptic with bounded Lipschitz coefficients and
$B=O_{C^{0,\alpha}}(L^{-1})$ by the scaled Christoffel symbols.
Interior and zero-Dirichlet Schauder estimates give
$\|U_R\|_{C^{2,\alpha}}\le C L^{-1/2}$ on $1/2\le|y|\le1$.
As $L\ge\epsilon R$, the trial bound improves to $1/4$ for large $R$.

\paragraph{Heights on compact interior sets.}
If $\gamma$ is future timelike for $g$, translate its points by the
$T$-flow through the variable time
\begin{equation}\label{eq:timetrans}
 \alpha(\ell)=-k_s^{-1}\int_0^\ell w_s(\dot\gamma)\,d\ell .
\end{equation}
The new tangent is the pushforward of $A_s^{-1}\dot\gamma$, hence is
future timelike for $g_s$. The projected path is unchanged. Join points
of a fixed compact base annulus to and from a fixed distant stationary
orbit by timelike curves in the original exterior. We can use this
same orbit by adjoining slow spatial paths in the connected timelike
end. Openness of chronology and a finite cover give piecewise smooth
families of bounded auxiliary length in a common compact set. The
changes of time in \eqref{eq:timetrans} are bounded. Take the annulus
to cover the core between the collar rim below and the controlled
end, with room to spare. Choose $R$ large enough also to contain all
these projected paths in its interior. At fixed $R$, spacelikeness bounds the slope on the compact
annulus in the asymptotic end from the chosen orbit to the outer
sphere, since $T$ is timelike there for every $s\ge\epsilon$.
The zero outer data then bound the height on that orbit by a
constant allowed to depend on $R$. Monotonicity of $v_s$ now bounds
the heights on the annulus in both directions.

When $s\downarrow0$ and $R\to\infty$ we will translate each graph
to pass through one fixed event of the chosen orbit. Each finite
translation extends as a germ at $S$. The same paths then bound
heights on any fixed compact interior set, since eventually the paths
lie inside $r<R$ and $k_s\ge1/4$ in \eqref{eq:timetrans}.

\subsection{Angle control and the first collar}\label{sec:collar}

We give the local angle estimate used below, following
\cite[Appendix B]{Radu}. On a compact maximal piece let $\sigma$ be a
smooth future-increasing time. Work on its positive part with
$\sigma\le B$, $\alpha=|d\sigma|_{\rm time}\ge c>0$,
uniform $C^2$ metric and inverse bounds and uniform $C^3$ time bounds
in fixed charts. Put $V=-\nabla\sigma/\alpha$, $v=-g_s(n_s,V)\ge1$.
Writing $K$ for the second fundamental form on the graph, one has
\[
 \Delta v\ge (1-\delta)|K|^2v-C_\delta v^3,\qquad
 |dv|\le |K|_{\rm op}\sqrt{v^2-1}+Cv^2 .
\]
Indeed use a tangent orthonormal frame geodesic at the point. The
normal term in the twice differentiated $n_s$ gives $|K|^2v$, and
Codazzi gives a term bounded by $|\Ric_s(n_s,V-vn_s)|$. In a frame
based on $V$ the normal and unit tangents have components $O(v)$.
Thus the Ricci term and the second derivatives of $V$ cost $O(v^3)$,
and the cross terms $O(|K|v^2)$ are absorbed by Young's inequality.
The first derivative uses the tangent projection of $V$.

Set $\eta=\log v$. Trace-freeness in dimension three gives
$|K|_{\rm op}^2\le2|K|^2/3$. Thus
$|d\eta|^2\le(1+\delta)2|K|^2/3+C_\delta v^2$.
Using $\delta=1/20$ in both bounds gives
\[
 \Delta\eta\ge |d\eta|^2/4-Cv^2,\qquad
 |\Delta\sigma|\le Cv^2,\qquad |d\sigma|_{\Sigma_s}^2=\alpha^2(v^2-1).
\]
At an interior maximum of $\eta+\lambda\log\sigma$ this implies
\[
 (\lambda^2/4-\lambda)\alpha^2(v^2-1)\le Cv^2(B^2+\lambda B),
\]
impossible for $v>2$ and fixed large $\lambda$. Hence $\sup\sigma^\lambda v$
is bounded by the maximum of $2B^\lambda$ and its boundary supremum
on $\sigma>0$.

\paragraph{The collar estimate.}
Return to \eqref{eq:boost} for $g_s$. Along each line of constant
$\rho,y$, $v_s$ increases strictly and is $z$ plus a bounded periodic
function of $z$, since the point on the balanced cut has angular
coordinate $P_{-z}y$. Hence the section is a graph over the full collar
in these coordinates. At its fixed small outer rim the compact height
estimate bounds $z$. This holds both for positive parameter limits
and after the above translation for limits at zero.

Use upper and lower barriers $z=c\mp L\rho$. They are stationary
translates of the barriers at $c=0$, since translation just permutes
the angular points. At $c=0$ their normal heights are
$x^0=\mp\kappa_H L(x^1)^2+O((x^1)^3)$. Thus at $S$ their mean curvatures
differ from that of $z=0$ by $\mp2\kappa_H L$. Choose $L$ large, then
the common collar small to make both spacelike with strictly negative
upper and strictly positive lower mean curvature. Sliding from either
side, an interior first contact contradicts comparison. At $S$ equality
of boost heights gives equal tangent planes. In the normal graph
coordinates the one-sided second derivative test gives the same
comparison, since a quadratic form nonnegative on the inward half-space
is nonnegative on the whole tangent space. Consequently the bound at
the rim yields a common bound on $|z|$, hence
\[
 |x^0|\le c_0 x^1,\qquad c_0<1 .
\]

After shrinking, the graphs lie in the rescaled fiber charts with
$\partial_{x^0}$ uniformly timelike. Along each angular ray $x^1$
increases, since a stationary value would give a timelike tangent and
the initial derivative is positive. Also $x^1\ge\rho$. This gives normal
graphs on a common half-cylinder, with zero face data and bounded
boundary angle by the cone bound. In small spatial half-balls about
the face with coordinates orthonormal at the center take
\[
 \sigma=\delta_0+x^0-c_1\sqrt{\eta_0^2+|x_{\rm sp}|^2},
 \qquad c_0<c_1<1 .
\]
This time has a uniform timelike margin. Choose $\delta_0$ less than
$(c_1-c_0)$ times the radius, then $\eta_0$ small. It is negative on
the artificial hemispherical boundary and uniformly positive on a
smaller half-ball. The angle estimate and \sect{sec:regularity}
give smooth compactness there up to the face. A finite covering works
uniformly. If $x^0=F_s(x^1,y)$, the smooth bounds also hold for
$F_s/x^1=\int_0^1\partial_1F_s(t x^1,y)\,dt$. Inverting
$\rho=x^1\sqrt{1-(F_s/x^1)^2}$ near zero gives smooth compactness
in boost height on a smaller common collar.

\subsection{A common time on the interior and closedness}\label{sec:compact}

Take admissible $s_j\to s_*\in[\epsilon,1]$ at fixed large $R$.
Use the collar and a fixed interior end sphere as controlled rims.
It remains to find a common temporal function on a compact interior block
containing the graphs between the controlled rims. We give a direct argument
in place of the proper-time criterion in \cite[Lemma B.2]{Radu}. On a
slightly larger compact neighborhood write $g_j=g_{s_j}\to g_*$. By the
height and upper lapse bounds the future-increasing functions $v_j=t-u_{s_j}$
satisfy
\[
 |v_j|\le M_0,\qquad -g_j^{-1}(dv_j,dv_j)\ge a^2>0.
\]
Let $\varphi_t$ denote the short flow of a smooth future $g_*$-unit timelike
field $V$, with $|t|\le b_0$ in this neighborhood. Use $V$ to split time and
space. For a future $g_*$-null $X$ with $-g_*(V,X)=1$, write
\[
 X_t=(\varphi_t)_*X=A_t V+E_t,\quad E_t\perp V,\qquad
 A_t-|E_t|=b(p,X)t+O(t^2).
\]
Here $A_0=|E_0|=1$, so all bounds are uniform and $1/2\le|E_t|\le2$ after
shrinking $b_0$. Along the flow put $h(t)=dv_j(V)|_{\varphi_t p}>0$
and let $d(t)$ be the spatial norm of $dv_j$ at the same point. Then
$d^2-h^2\le-a^2+\epsilon_j(h^2+d^2)$, $\epsilon_j\to0$. Thus
$d\le(1+C\epsilon_j)h-a^2/(2h)$, giving along the flow
\[
 dv_j(X_t)\ge b(p,X)t h-C(t^2+\epsilon_j)h+c/h .
\]

The coefficient of $th$ has no sign and we have no upper bound
for $h$. We choose an average along the flow that cancels the first
moment of the weighted $h$, up to endpoint terms, and controls the
second moment by the positive contribution from $1/h$.
For $\lambda>0$ define $\tau_j(p)$ by
\[
 \int_{-b_0}^{b_0}u\,dt=0,\qquad
 u(t)=\tanh\big(\lambda(v_j(\varphi_t p)-\tau_j(p))\big).
\]
The integral decreases with strictly negative derivative through zero
between the endpoint values of $v_j$, so $\tau_j$ is smooth.
Put $w=\lambda(1-u^2)$ and add masses $1\mp u(\pm b_0)$ at $\pm b_0$
to $u'\,dt=wh\,dt$ to form a positive measure $\mu$ of mass two.
Integration by parts gives $\int t\,d\mu=0$. Take $u(t_0)=0$ and
$I=\int(w/h)\,dt$. Integrating by parts on either side of $t_0$ gives
\[
 E=\int(t-t_0)^2\,d\mu=2\int |t-t_0|(1-|u|)\,dt
 \le 2\sqrt{EI}/\lambda
\]
by Cauchy--Schwarz and $(1-|u|)^2/u'\le w/(\lambda^2 h)$.
Since the first moment vanishes, only the endpoint masses contribute
to the error
\[
 \left|\int twh\,dt\right|\le b_0^{-1}\int t^2\,d\mu
 \le E/b_0\le 4I/(b_0\lambda^2).
\]
Differentiating the defining equation and using $\int wh\,dt\le2$ gives
\[
 d\tau_j(X)\int w\,dt=\int w\,dv_j(X_t)\,dt
 \ge(c-C_{b_0}/\lambda^2)I-C\epsilon_j .
\]
For fixed $\lambda$, $I$ is uniformly positive by Cauchy--Schwarz,
since $w\ge\lambda/\cosh^2(2\lambda M_0)$ and $\int h\,dt\le2M_0$.

Fix $\lambda$ large and then one sufficiently large index $j_0$.
We obtain $d\tau_{j_0}(X)>0$ on all future $g_*$-null directions.
By compactness the same smooth function $\tau_{j_0}$, shifted to be
at least one, is uniformly temporal for all sufficiently large $j$.
The angles at the two rims are bounded also relative to this fixed
time by compactness of the timelike frames. The estimate of
\sect{sec:collar} controls the normals throughout the intervening region.

Near any interior cluster point take a box with future timelike
verticals. Each meets the graph at most once by strict increase of
$v_s$. Lift short spatial segments away from the walls. The slope
bound and closedness of $\{v_s=0\}$ give a common graph radius,
so \sect{sec:regularity} gives smooth local limits.

For each interior base point $x$ consider all limiting heights on
subsequences of graph points with bases tending to $x$ and lapses
tending to zero. This set is compact by the height bounds and diagonal
selection. At its largest height, if any, take such a local limit patch.
Its nonnegative lapse vanishes nearby by \eqref{eq:lapses} and the
strong minimum principle. Thus $T$ is tangent there and a short segment
of the same orbit at larger $t$ lies on the patch. Smooth convergence
gives larger limiting heights of the same kind, a contradiction.

Hence the lapses are bounded away from zero on interior compact sets.
Inverting stationary projection on smaller patches now gives local
smooth bounds for the single-valued graph functions and a diagonal
limit. It agrees off $S$ with the smooth collar limit. At $S$ Hopf
and \eqref{eq:face} give the smooth angular inverse of \sect{sec:sym}.
On the last annulus the $C^{2,\alpha}$ bound and higher
zero-Dirichlet estimates give compactness up to $r=R$. Since the trial
bound improved to $1/4$, this proves closedness and hence existence on
$[\epsilon,1]$. The lapse bound follows from $\ell\le1+C/(sR)$.
We keep these graphs with the outer estimate \eqref{eq:rim}
and the stated bound on $U_R$.\nobreak\hfill$\square$

\subsection{Focusing from a moving outer sphere}

Use one family of end charts for focusing and for \sect{sec:limit}.
Write $g=-f(dt+\theta)^2+\bar g$ and set
$r=Re^\sigma$, $|\sigma|\le2$, $\mu=\max(1,sR)$ and
$\hat t=Rk_st/\mu^2$. By \eqref{eq:action},
\[
 \mu^{-2}g_s=-\lambda(d\hat t+\vartheta)^2+G,\qquad
 \lambda=\frac{\mu^2 f}{R^2D_s},\quad G=\frac{D_s}{\mu^2}\bar g,\quad
 \vartheta=\frac R{\mu^2}(D_s\theta+w_{s,\mathrm{sp}}).
\]
In these charts, uniformly for $0\le s\le1$ with $R$ large,
\[
 (\lambda,G,\vartheta)=
 (e^{2\sigma}/h_R^2,h_R^2(d\sigma^2+d\Omega^2),0)+O_{C^3}(R^{-1}),
 \qquad h_R=(M+sRe^\sigma)/\mu .
\]
Indeed $R\chi_s/\mu=e^{-\sigma}h_R+O_{C^3}(R^{-1})$,
$h_R$ is bounded above and below, and the cylindrical components of
$\theta,w_{s,\mathrm{sp}}$ are respectively $O_{C^3}(R^{-1})$ and
$O_{C^3}(\mu R^{-2})$ by \eqref{eq:farprimitive}. Thus $t$ is temporal
far out and the cylinders are timelike.

On $t=0$, $r=R$ let $L$ be the future outgoing null normal with
$g_s(T,L)=-k_s$, cf.\ \cite[Proposition 4.1]{HLLZ}. In the scaled
metric the covector of $RL$ is $-d\hat t+\alpha d\sigma$ with
$\alpha$ the larger root of the null equation. It is simple since
$d\hat t$ is timelike and $d\sigma$ spacelike. The expansion
$R\theta_L$ is minus the angular trace of the Christoffel symbols
paired with this covector. On the compact family of models
$(RL)^\sigma=1$ at $\sigma=0$, giving expansion $2h_R'/h_R$.
Thus by smooth dependence on the metric and its first derivatives,
on the spheres $\mathcal C_s$ taken at $R=R_s=R_0s^{-2/3}$ we have
\begin{equation}\label{eq:outer}
 |\mathcal C_s|_{g_s}=4\pi(M+sR_s)^2(1+O(R_s^{-1})),\qquad
 \theta_L=\frac{2s}{M+sR_s}+O(R_s^{-2})>0 .
\end{equation}
The power $2/3$ gives both $sR_s\to0$ and $R_s^{-2}=o(s)$ as
$s\downarrow0$. The area therefore tends to $4\pi M^2$ while the
leading expansion dominates the error. One large $R_0$ suffices
for all $0<s\le1$ since $(M+sR_s)/(sR_s^2)\le M/R_0^2+1/R_0$.

Fix $0<s\le1$ and take the graph constructed in
Proposition~\ref{prop:max} with $R>2R_s$ sufficiently large.
For the causal comparison alone use the time
\[
 \tilde v_s=t-\varpi(r/R)u_s,\qquad
 \varpi=1\ \text{on }[0,1/2],\quad \varpi=0\ \text{on }[3/4,\infty),
\]
with a fixed smooth cutoff, extending the product by zero. On
$1/2\le|y|\le3/4$ the proposition gives
$\|\varpi U_R\|_{C^1}=O_s((sR)^{-1/2})$.
The scaled metric tends to Minkowski as $R\to\infty$ at fixed $s$,
so $\tilde v_s$ is temporal there as well.

Its levels are Cauchy. At infinity $\tilde v_s=t$ and causal curves
have bounded radial speed. Near $S$, $\tilde v_s=v_s$ and in the
splitting with shift $X_s$ the speed bound is
$|\dot x+X_s|_{h_s}\le N_s$. For distance $\rho$ to $S$ in the
section, $N_s,X_s(\rho)=O(\rho)$, so $|\dot\rho|\le C\rho$.
Thus neither end is reached in finite time, and bounded speed on
compact sets proves the claim. Write $\tilde\Sigma_s=\{\tilde v_s=0\}$.
It agrees with the maximal graph inside the comparison cylinder.

Translate the sphere to $\mathcal C_{s,t}$ far enough to the future that
$\min_{\mathcal C_{s,t}}\tilde v_s>0$. Take the chronological past
in $(\D,g_s)$ and set
\[
 D_t=\tilde\Sigma_s\cap\partial I^-(\mathcal C_{s,t})\cap\{r<R_s\}.
\]
For fixed small
$\eta>0$, the compact annulus from distance $\eta$ to the cylinder
lies in $I^-(\mathcal C_{s,t})$ for large $t$, by \eqref{eq:timetrans} and
timelike translation on the cylinder. For each finite $t$ the speed
bound near $S$ excludes a smaller collar from that past. Thus $D_t$
is compact in $0<\rho<\eta$ and meets every normal segment from $S$ to
$\rho=\eta$.

Every point of $D_t$ is reached by following an outgoing null normal
of the sphere to the past. Indeed approximate the point from
$I^-(\mathcal C_{s,t})$. The speed bounds keep the connecting timelike
curves in one compact set with uniformly bounded velocities after
rescaling their $\tilde v_s$ intervals to $[0,1]$. A uniformly convergent
subsequence gives a causal connection by local closedness of causal
cones in convex normal boxes. It is a null geodesic normal to the
sphere, since a corner, timelike segment or nonorthogonal endpoint
would allow a timelike shortcut, in the last case by varying the
endpoint as below. An inward future tangent at the sphere would
mean the ray had crossed the cylinder and returned from outside.
Since $t$ increases outside the cylinder and $T$ is timelike on
the cylinder, the earlier crossing would lie in the chronological
past of the sphere, a contradiction.

Follow these past normals to $\tilde\Sigma_s$. The map is defined by
the Cauchy property and is smooth by transversality. Restrict to the
compact preimage of $D_t$. No point of such a ray up to intersection
can be reached from the sphere by a past timelike curve.

We use one second variation here and in the stability test below.
Parametrize each segment $[0,b]$ affinely to the past and write $k$
for its tangent. Choose $k(0)=-L$, translating $L$ with the sphere.
Fix the last point or let it vary on a spacelike two-surface normal to $k$
also disjoint from the strict past of the sphere. On the screen
$k^\perp/\R k$ put $\mathcal R V=R(V,k)k$, with
$R(X,Y)=[\nabla_X,\nabla_Y]-\nabla_{[X,Y]}$. At either free end
identify the screen with the surface tangent plane and set
$B(V,V)=g_s(\nabla_V k,V)$ using the corresponding null normal.
For any smooth screen field $V$,
\[
 I_b(V)=B_0(V_0,V_0)-B_b(V_b,V_b)
       +\int_0^b (|V'|^2-\langle\mathcal R V,V\rangle)\,d\lambda\ge0 ,
\]
with $V_b=0$ and no last boundary term at a fixed end. Indeed lift
$V$ by adding multiples of $k$ to meet the endpoint conditions.
Squared speed has zero first variation and second-order coefficient
equal to the integrand plus $(g_s(W,k))'$ for variation acceleration
$W$, by commuting derivatives. The endpoint pairings are $-B(V,V)$
by orthogonality, or zero at a fixed end. Prescribe their interpolation
to make the coefficient constant $I_b(V)/b$. This is compatible by
integration. Extend the endpoint accelerations and correct the pairing
by a field pairing to one with $k$. Exponential coordinates realize
these two jets, extending the cubic remainders of endpoint curves
by cutoffs. A negative constant would give past timelike curves.

In a parallel orthonormal screen frame the differential of the
normal congruence at fixed parameter satisfies
$J''+\mathcal R J=0$, $J(0)=\mathrm{Id}$, $J'(0)=B_0^\sharp$, by differentiating
the geodesic equation. Whenever $J(b)$ is invertible test with
$V=E-JJ(b)^{-1}E$ for each constant frame vector $E$. Integration
by parts in the Jacobi terms contributes only
$-\langle J'(b)J(b)^{-1}E,E\rangle$ after initial cancellation.
Summing gives
\[
 0\le\sum_E I_b(V)=\tr B_0-\int_0^b\Ric_s(k,k)\,d\lambda
                  -(\log|\det J|)'(b).
\]
As $k(0)=-L$, \eqref{eq:outer} gives $\tr B_0=-\theta_L<0$.
Null convergence then implies that
$|\det J|$ decreases wherever positive. By continuity no interval of
positivity can start at a zero, so the area ratio never exceeds one.

The variable hitting time adds only multiples of $k$, preserving
screen area. Normal projection onto $S$ multiplies the area Jacobian
by at most $1+O_s(\eta)$. The composite covers $S$. Apply change of
variables on disjoint Borel pieces of countably many inverse charts.
Critical images have zero area since in compact coordinate patches
each mesh square of side $h$ meeting the critical set maps within
$O(h^2)$ of a segment of length $O(h)$ by Taylor's formula, giving
total area $O(h)$. Hence
\[
 |S|_{g_s}\le(1+O_s(\eta))|\mathcal C_s|_{g_s}.
\]
First let $\eta\downarrow0$, then $s\downarrow0$ in \eqref{eq:outer}.
This proves the upper bound in \eqref{eq:targetarea}.

\subsection{A support at the cut and one scalar test}\label{sec:stability}

Fix $s>0$ and consider outward variations of $S$ in $\Sigma_s$. Write
$n=n_s$, $\nu$ for the outward normal, $l=n+\nu$ and
$\zeta(A)=g_s(\nabla_A n,\nu)$ on $TS$. Let $K_S$ denote Gauss
curvature and $\mathcal W_S=\sum_{j=1}^2|(\F_{js})_{23}|^2$ in a positive
orthonormal tangent frame $(e_2,e_3)$. The derivative of the outgoing
expansion under velocity $q_0=\varphi\nu$ is
\begin{equation}\label{eq:stabop}
 \mathcal L_\zeta\varphi=-\Delta\varphi+2\zeta\cdot d\varphi+
     (K_S-\mathcal W_S+\diver\zeta-|\zeta|^2)\varphi .
\end{equation}
Indeed $S$ is totally geodesic and $\nabla_A l=\zeta_A l$.
For tangent coordinates commuting with the variation and orthonormal
at the point, the derivative of the inverse metric multiplies a zero
second form. The trace to compute is
\[
 \sum_A\big(g_s(\nabla_A\nabla_{q_0} l,e_A)
       +g_s(R(q_0,e_A)l,e_A)
       +g_s(\nabla_A l,\nabla_A q_0)\big).
\]
Tangentially $\nabla_{q_0}l=-d\varphi+\varphi\zeta$ by orthogonality.
The last term sums to $\zeta\cdot d\varphi-\varphi|\zeta|^2$.
In the frame $e_0=n,e_1=\nu$ use
$R_{abcd}=g_s(R(e_a,e_b)e_d,e_c)$. Gauss and zero scalar curvature give
$R_{2323}=K_S$, $\sum_A R_{1A1A}=\Ric_{00}-K_S$, and
$\sum_A R_{1AA0}=-\Ric_{10}$. Thus the curvature term is
$\varphi(K_S-\Ric_{00}-\Ric_{10})$. The absence of mixed field
components gives $\Ric_{00}=\mathcal W_S$, $\Ric_{10}=0$.

There is no smooth $\varphi>0$ with $\mathcal L_\zeta\varphi<0$
everywhere. Otherwise the variations
$S_\epsilon=\{\rho=\epsilon\varphi(y)\}$ have strictly negative
future outward expansion for all small $\epsilon>0$, where $\rho$
is distance from $S$ in the section and $y$ is the footpoint.
Use the same compact cut $D_t$ as above. Take
\[
 \epsilon=\min_{D_t}\rho/\varphi(y)>0,\qquad
 p\in S_\epsilon\cap D_t .
\]
This $\epsilon$ tends to zero as $t\to\infty$. The inner region
$0<\rho<\epsilon\varphi(y)$ misses $I^-(\mathcal C_{s,t})$, since
otherwise a radial segment from the excluded collar would meet
$D_t$ at a smaller ratio. Openness excludes this strict past also
on $S_\epsilon$.

Take a connecting null geodesic from $p$ to $\mathcal C_{s,t}$ with
initial tangent $k$. It is orthogonal to $S_\epsilon$ and outward.
Indeed moving $p$ with velocity $V$ changes squared separation from
$\exp_p(\delta k)$ at rate $-2\delta g_s(k,V)$ for small $\delta>0$.
A nonzero tangential pairing would give a timelike shortcut for one
sign of $V$. An inward $k$ would give one by moving along the inward
normal into the excluded region.

Reverse the ray and use the preceding second variation with both
ends free. The two parallel orthonormal screen fields give
\[
 0\le\sum_E I_b(E)=\tr B_0-\tr B_b-\int_0^b\Ric_s(k,k)\,d\lambda<0 .
\]
Indeed the past expansion is negative at $\mathcal C_{s,t}$ and
positive at $S_\epsilon$ by the outward orientation just proved.
This contradiction uses no regularity of $D_t$.

For $\varphi=e^v$ the excluded strict inequality concerns the quotient
\[
 e^{-v}\mathcal L_\zeta(e^v)
 =K_S-\mathcal W_S+\diver(\zeta-dv)-|\zeta-dv|^2.
\]
Let $m$ be the mean of $K_S-\mathcal W_S$ and solve on $S$
\[
 \Delta v=K_S-\mathcal W_S+\diver\zeta-m,\qquad \int_S v\,d\mu_s=0 .
\]
The quotient is $m-|\zeta-dv|^2$, so $m\ge0$ by exclusion of a
strictly negative test. Write
$\Omega_s\,d\mu_s=(\F_{1s},\F_{2s})|_{TS}$ and let
$\langle\Omega_s\rangle$ be its mean density. Gauss--Bonnet,
$\mathcal W_S=|\Omega_s|^2$ and \eqref{eq:transflux} give
\begin{equation}\label{eq:fluxbound}
 \frac{16\pi^2}{|S|_{g_s}}\big(s^2q^2+a_s^2M^2\big)
 +\int_S|\Omega_s-\langle\Omega_s\rangle|^2\,d\mu_s\le4\pi .
\end{equation}
This proves the lower bound of \eqref{eq:targetarea}. The upper
bound forces equality at zero, so the variance tends to zero.
Smoothness on the fixed sphere gives
\begin{equation}\label{eq:densities}
 |S|_{g_0}=4\pi M^2,\qquad
 (\F_{1,0},\F_{2,0})|_{TS}=(0,i/M)\,d\mu_0 .
\end{equation}

\section{A vanishing integral on the maximal sections}\label{sec:flux}

We will cancel the electric energy of the second field in the
lapse equation, leaving a sum of nonnegative terms. For $0<s<1$
use the rescaled stationary field
\[
 Y_s=\frac{a_s}{k_s}T=N n_s+X,\qquad N=\frac{a_s}{k_s}N_s .
\]
Here $N_s$ is the lapse of $T$ in \eqref{eq:lapses}. We suppress $s$
on the induced metric $h$, second fundamental form $K$ and spatial
quantities. Write $F_{js}=\re\F_{js}$ and use
\[
 E_j=-\iota_{n_s}F_{js},\qquad B_j=-\iota_{n_s}*_s F_{js},
 \qquad E=E_2,\quad B=B_2 .
\]
Thus on the section $F_{js}=-*_h B_j$ and $*_s F_{js}=*_h E_j$.
We identify spatial vectors and covectors by $h$. Define
\begin{equation}\label{eq:shift}
 C=c_1+ic_2=\frac{a_s\Phi}{\chi_s},\qquad
 -p+ib=1-\frac{1+s}{\chi_s}=-\frac{a_s^2 W}{\chi_s}-s .
\end{equation}
These are potentials for $Y_s$ with a constant shift in the second.
The symbol $C$ hereafter denotes this scalar. Using
$f=1-2\re U+|\Phi|^2$ yields
\begin{equation}\label{eq:norm}
 N^2-|X|^2=a_s^2 f/D_s=p^2+b^2+|C|^2-1 .
\end{equation}
In \eqref{eq:Kchange} the pair $Q$ is now $(C,-p+ib)$, and the
field $aY$ there is $Y_s$. Hence
\begin{equation}\label{eq:shiftK}
 dY_s^{\flat_s}+i*_s dY_s^{\flat_s}
       =2\big[(-p-ib)\F_{2s}+\bar C\F_{1s}\big] .
\end{equation}
These identities extend to $s=0$ wherever the corresponding spatial
objects are defined.

On a maximal section let $P=c_1E_1+c_2 B_1$. Contracting the Maxwell
forms and differentiating $N=-g_s(n_s,Y_s)$ gives
\begin{equation}\label{eq:first}
 \begin{aligned}
 dp&=NE-X\times B,& db&=-NB-X\times E,\\
 dN&=pE-bB-P-K(X,\cdot).
 \end{aligned}
\end{equation}
These are spatial differentials. For the last formula,
$dY_s^{\flat_s}(n_s,A)=2(dN(A)+K(X,A))$ for tangent $A$.
The constraints give $\diver E=\diver B=0$, and the two triple
products cancel in $dp\cdot E+db\cdot B=N(|E|^2-|B|^2)$.
Subtracting this identity from the maximal lapse equation gives
\begin{equation}\label{eq:current}
 \begin{aligned}
 \mathcal J&=-dN+pE+bB,\\
 -\diver_h \mathcal J&=N e_s^2,\qquad
 e_s^2=|K|^2+2|B|^2+|E_1|^2+|B_1|^2 .
 \end{aligned}
\end{equation}

\paragraph{The outer boundary.}
Fix $0<s<1$. Return to the maximal graph constructed in
Proposition~\ref{prop:max}, using it all the way to $r=R$.
The cutoff defining $\tilde v_s$ plays no role in this integral.
On the outer sphere $S_L$ of radius $L=sR$, $Y_s=(a_s/s)\partial_{t_s}$,
so $X=(a_s/s)\bar X$. The normals there are bounded, and
\eqref{eq:Fs} and \eqref{eq:shift} give $\F_{js}=O_s(L^{-2})$
and $C,b=O_s(L^{-1})$. Thus \eqref{eq:first} and the sign in
\eqref{eq:rim} give, with $\nu$ pointing out,
\[
 \mathcal J(\nu)=K(X,\nu)+P(\nu)+2b B(\nu)\ge -c(s)L^{-3}.
\]
Since $S_L$ has area $O_s(L^2)$, the outer flux is at least $-c(s)/L$.

\paragraph{The bifurcation sphere.}
At $S$ let $\nu$ point into the exterior in $\Sigma_s$ and write
$z=z_s(\rho,y)$ for the boost graph in \eqref{eq:boost}.
The radial derivative at fixed $y$ is $\nu$ there, since its
projection onto the normal plane is the unit spacelike vector
$(\sinh(\kappa_Hz_s),\cosh(\kappa_Hz_s))$
and its tangential component vanishes. By \eqref{eq:face},
\[
 \partial_\nu N=\frac{a_s\kappa_H}{k_s}(1-Y_Sz_s).
\]
The area form $d\mu_s=k_s\,d\mu$ is preserved by $Y_S$, so
$\int_S Y_S z_s\,d\mu_s=0$. Thus the mean of $\partial_\nu N$
equals its value $a_s\kappa_H/k_s$ at the zero $p_*$ of $Y_S$.

On $S$ the flux densities satisfy
\[
 E_j(\nu)=\im\Omega_{s,j},\qquad B_j(\nu)=-\re\Omega_{s,j}.
\]
These values are independent of the normal boost. They and the
potentials have smooth limits on $S$ by the spacetime construction,
before any convergence of the graphs has been proved.
At $s=0$ the potential $p$ is constant on $S$, since
$d_Sp=-\iota_{T/k_0}(F_{2,0}|_{TS})=0$ by \eqref{eq:densities}.
Call this constant $d_0$. For $0<s<1$ we have $X(p_*)=0$, so
\eqref{eq:first} gives
\[
 \frac{a_s\kappa_H}{k_s}=(pE-bB-P)(\nu)\big|_{p_*}
 \longrightarrow d_0/M .
\]
In particular $d_0=M\kappa_H/k_0>0$. For each $0<s<1$ choose the
outer radius $R_{\rm out}(s)>2R_s$ so large that $L=sR_{\rm out}(s)>e^2$
and the outer flux bound satisfies $c(s)/L\le s$.
At $S$ the outward normal of the truncated section is $-\nu$.
Integrating \eqref{eq:current} and using the mean formula gives
\begin{equation}\label{eq:vanish}
 0\le \int_{\Sigma_s}N e_s^2\,d\vol_h
 \le s+\int_S\left(pE(\nu)+bB(\nu)-\frac{a_s\kappa_H}{k_s}\right)d\mu_s
 \longrightarrow0\qquad (s\downarrow0)
\end{equation}
by \eqref{eq:densities}.

\paragraph{Mass, charge and the area of the bifurcation sphere.}
At $s=0$, \eqref{eq:densities} gives $d_SC=0$ since $T$ is tangent
to $S$ and $dC=\iota_{T/k_0}\F_{1,0}$. Thus $C$ is constant on the
connected sphere $S$. Since $A_0$ maps $TS$ onto itself,
\eqref{eq:Fs} gives $\F|_{TS}=-(C/2)H|_{TS}$. Integration
using \eqref{eq:flux} yields $C|_S=q/M$. Put $b_\star=b(p_*)$ at
$s=0$. Since $T(p_*)=0$, \eqref{eq:norm} gives
$1-q^2/M^2=d_0^2+b_\star^2>0$, hence $M>q$.
Finally, $1/U(p_*)=1+d_0-i b_\star$ and $\chi_s=U+s(1-U)$.
Using \eqref{eq:areaS} and \eqref{eq:densities}, we find
\[
 \frac{|S|_{g_s}}{4\pi M^2}
 =\frac{k_s}{k_0}
 =|1+s(d_0-i b_\star)|^2
 =1+2d_0s+(1-q^2/M^2)s^2,\qquad 0\le s\le1 .
\]

\section{A global limiting section}\label{sec:limit}

Translate these graphs through the fixed event of the compact height
estimate. This preserves \eqref{eq:vanish} by stationarity. We will
bound $N_s$ on every fixed compact block for $s$ sufficiently small.

\subsection{A bound on large spheres}

Let $m_s(r)$ be the maximum of $N_s/k_s$ on the graph over $|x|=r$.
Fix $A>\max(2,1/M)$. We claim $m_s(r)<Ar$ for all sufficiently
large $r\le R_{\rm out}(s)$, uniformly in $0<s<1$. Otherwise take
violations with $r\to\infty$. Since $m_s$ is continuous and at most
$2/s$, the bound is strict at the outer rim. At the last radius
$R\ge r$ of equality we have $sR\le2/A<1$, so $s\to0$ and
$e^2R<R_{\rm out}(s)$. By \eqref{eq:lapses} and the bound at $e^2R$
we have $N_s/k_s\le Ae^2R$ throughout the enclosed region.

In the end charts of the focusing argument $\mu=1$, $\hat t=Rk_st$.
Pass to $sR\to\ell$, and write $h_*=M+\ell e^\sigma$, $q_*=e^\sigma/h_*$.
Thus $(\lambda,G,\vartheta)$ tends to
$(q_*^2,h_*^2(d\sigma^2+d\Omega^2),0)$. For the graphs $\hat t=u$,
\eqref{eq:graph} gives
\[
 w=\frac{N_s}{k_sR\sqrt\lambda}\le\frac{Ae^2}{\sqrt\lambda},
 \qquad N\,d\vol_h=a_sR\sqrt\lambda\,d\vol_G .
\]
Hence $h\ge w^{-2}G$ and the normals and slopes are bounded on
$|\sigma|\le2$.
After translating $\hat t$ to make one graph value zero,
the heights are bounded as well. By \sect{sec:regularity} a subsequence
converges in $C^1$ on $|\sigma|\le1$ to a spacelike graph $u_\infty$.

Here $Y_s=a_sR\,\partial_{\hat t}$. Divide $p,b,N,X$ by $a_sR$
and denote the results by hats. Thus
\[
 \hat N=\frac{N_s}{k_sR}=\sqrt\lambda\,w,\qquad
 \hat X^\flat=-\lambda(du+\vartheta).
\]
Both converge uniformly, as do $h$ and its inverse. On $|\sigma|\le1$
we have $\hat N\ge c>0$, so \eqref{eq:vanish} gives
\[
 \int_{|\sigma|\le1}|B|_h^2\,d\vol_h
 \le\frac{1}{2c\,a_sR}\int_{\Sigma_s} N e_s^2\,d\vol_h
 \longrightarrow0 .
\]
With $E,B$ unchanged, \eqref{eq:first} becomes
\[
 \hat N E=d\hat p+\hat X\times B,\qquad
 \hat X\times E=-d\hat b-\hat N B .
\]
By \eqref{eq:shift}, $(\hat p,\hat b)\to(q_*,0)$ in $C^1$.
The first equation gives $E\to dq_*/\hat N_\infty$ in $L^2$.
The second then gives $\hat X_\infty\times dq_*=0$, everywhere by
continuity. Since $\hat X_\infty^\flat=-q_*^2du_\infty$ and
$q_*'=Me^\sigma/h_*^2>0$, the limiting graph is radial.

The vector $\hat X$ is the shift in \eqref{eq:graph} for
$z=\hat t$. Its flux through $\sigma=0$ vanishes on each graph.
Passing to the limit by $C^1$ convergence of the graphs gives
\[
 0=4\pi h_*(0)q_*^2(0)w_\infty(0)u_\infty'(0).
\]
Hence $w_\infty(0)=1$, contradicting
$A=\lim m_s(R)/R=q_*(0)\le1/M$.

\subsection{Compactness down to zero}

For each compact block fix a large enclosing sphere. The bound there
and \eqref{eq:lapses} control $N_s$ on the enclosed region.
The fixed-event normalization gives compact height bounds and the
smooth collar.
On each interior block the enlarged lapse bound gives the uniform
timelike margin for $dv_s$. The common time, angle estimate and
diagonal compactness of \sect{sec:compact} now apply between the
collar and these controlled outer rims. In particular the largest
limiting height argument of \sect{sec:compact} excludes degeneration
of the lapse on interior compact sets. Inverting stationary projection
there gives a single graph $t=u_0$ with positive lapse in the interior
and a smooth extension to $S$.

Put $\tau=k_0(t-u_0)$ and write $Y=T/k_0=\partial_\tau=Nn+X$.
By smooth convergence and positivity of $N$, \eqref{eq:vanish} gives
$K=B=E_1=B_1=0$ on $\tau=0$ and hence on all its translates.
Thus the section is totally geodesic and $X$ is Killing on each leaf.

\section{Rigidity and the physical exterior}\label{sec:recovery}

\subsection{The remaining electric field}

On the section $\tau=0$ and its translates, $\F_{1,0}=0$ implies
that the potential $C=\Phi/U$ is constant. Undoing the invertible
pointwise pullback in \eqref{eq:Fs} gives $\F=-CH/2$ on $\D$.
The original fluxes \eqref{eq:flux} determine $C=q/M=:\beta$.
The identities \eqref{eq:norm}--\eqref{eq:first} give
\begin{equation}\label{eq:rigid}
 \begin{gathered}
 dp=NE,\qquad dN=pE,\qquad
 dX^\flat=2b *_h E,\\
 p^2-N^2=d_0^2,\qquad |X|^2+b^2=1-\beta^2-d_0^2 .
 \end{gathered}
\end{equation}
Here $X^\flat$ is spatial. The difference $p^2-N^2$ is constant
by the first two identities and equals $d_0^2$ at the face.
Thus $p>0$ throughout since $p=d_0>0$ there. At infinity
$p=r/M+O(1)$ by \eqref{eq:shift}.

Put
\[
 u=\log((p+N)/d_0),\qquad p=d_0\cosh u,\qquad N=d_0\sinh u .
\]
On each leaf \eqref{eq:rigid} gives $du=E$, so $\Delta_h u=0$ by the
Maxwell constraint. At $S$, $u=0$ and $\nu u=1/M$ by \eqref{eq:densities}.

Use ambient bars as in \sect{sec:regularity}. In the interior,
$K=0$ on every translated leaf. Thus
$\bar\nabla_V n=0$ for tangent $V$, so $\bar R(V,W)n=0$ for
tangent $V,W$. Since $[Y,n]=0$, the Killing equation gives
$\bar\nabla_Y n=\bar\nabla_nY=\nabla N$ by pairing with $V$
and differentiating $N=-g_0(Y,n)$. Extend $V$ by stationarity.
Commuting derivatives gives
\[
 \nabla_V\nabla N=\bar R(V,Y)n=N\bar R(V,n)n .
\]
Contracting Gauss and using \eqref{eq:EM} for the sole, purely
electric field gives in the interior, with $W_0=|du|_h^2$,
\[
 \Ric_h-N^{-1}\Hess_hN=W_0 h-2du\otimes du,\qquad
 \Ric_h=(p/N)\Hess_hu+W_0 h-du\otimes du .
\]

\subsection{Rigidity of the limiting section}

For the same harmonic system and drift identity in the static vacuum
setting, compare Agostiniani and Mazzieri~\cite[preprint, (3.13) and (4.4)]{AM}.
We have $R_h=2W_0$. Contracting the Ricci equation with $\nabla u$
gives $\Ric_h(\nabla u,\cdot)=p\,dW_0/(2N)$, so Bochner's identity reads
\[
 \tfrac12\Delta_h W_0=|\Hess_hu|^2
       +\frac{p}{2N}\langle dW_0,du\rangle_h .
\]
The last term cancels when taking the divergence of $dW_0/N$
since $dN=p\,du$. Thus
\begin{equation}\label{eq:bochner}
 \xi:=\frac{2}{p}\Ric_h(\nabla u,\cdot)=\frac{dW_0}{N},\qquad
 \diver_h\xi=\frac{2}{N}|\Hess_h u|^2
\end{equation}
in the interior. The first expression for $\xi$
is smooth up to $S$. There Gauss and total geodesicity give
$\xi(\nu)=2(M^{-2}-K_S)/(Md_0)$, of integral zero by
\eqref{eq:densities} and Gauss--Bonnet.

In an orthonormal frame adapted to the leaf, $\bar R(V,W)n=0$
eliminates all terms with a single normal index from
$\bar R_{abcd}\bar R^{abcd}$. Those with two normal indices enter
with positive sign. Thus this contraction is at least $|\mathrm{Rm}_h|_h^2$ by Gauss.
In the end charts of \sect{sec:area} at $s=0$ we have $\mu=1$.
The ambient $C^2$ estimates now bound $\Ric_h$ and $W_0=R_h/2$,
while $h\le G$ gives bounded area on $r=R$. There
$|\xi|_h=O(R^{-1})$ since $p=R/M+O(1)$.
Integrating \eqref{eq:bochner} out to these spheres and sending $R$
to infinity gives $\Hess_hu=0$, hence $W_0=M^{-2}$.

The function $u$ is positive off $S$ and tends uniformly to infinity
at the single end. Its finite closed strips are compact by stationary
projection and the smooth collar. The flow of $M^2\nabla u$ advances
$u$ at unit rate, meets the boundary transversely, and is isometric.
It therefore splits the section globally. The transverse Ricci
equation gives curvature $M^{-2}$ on the smooth spherical factor, so
\[
 h=M^2(du^2+d\Omega^2),\qquad 0\le u<\infty .
\]
The Killing equation and $\iota_{\nabla u}dX^\flat=0$ from
\eqref{eq:rigid} give $\nabla_{\nabla u}X=0$. Thus the parallel
flow carries $X|_S$ to $X$. Choose
oriented round coordinates with $X=\omega\partial_\phi$, allowing
$\omega=0$. Differentiating $X^\flat=M^2\omega\sin^2\theta\,d\phi$
and using $dX^\flat=2b *_h du$ gives $b=M\omega\cos\theta$,
including at the poles by continuity.

\subsection{Inverting the rotation}

Extend spatial forms by stationarity to annihilate $Y=\partial_\tau$.
Then
\[
 g_0=-N^2d\tau^2+h(dx+X\,d\tau,dx+X\,d\tau).
\]
Write $D=|U|^2$ and
\[
 \eta=(A_0^{-1})^*d\tau=d\tau-w_0,\qquad \eta(T)=D .
\]
Indeed $A_0^{-1}=I-T\otimes w_0/k_0$ and $d\tau(T)=k_0$.
The restriction of $\F_{2,0}$ to a leaf is $i *_hdu$, and its
contraction with $Y$ is $d(1-1/U)$. Thus \eqref{eq:Fs} gives
\[
 J_2=(A_0^{-1})^*\F_{2,0}
    =\eta\wedge d(1-1/U)+i *_hdu=-\frac{\bar U}{2U}H.
\]
Since $dw_0=-\re(\bar U H)$,
\[
 -d\eta=2\re(UJ_2)=\eta\wedge d\log D-2\im U\,*_hdu,\qquad
 d(\eta/D)=2b *_hdu=dX^\flat .
\]
Here $b=\im U/D$. By simple connectivity take a global primitive
\[
 dt_Q=\eta/D-X^\flat,\qquad Tt_Q=1 .
\]
It is a full affine coordinate on every complete stationary orbit.

Put $R=M(1+p)$, $a=-M^2\omega$,
$\Sigma_Q=R^2+a^2\cos^2\theta$, and $\Delta=R^2-2MR+a^2+q^2$.
Equation~\eqref{eq:rigid} and the expression for $b$ give
\[
 M^2-a^2-q^2=M^2d_0^2>0,\qquad
 \Delta=M^2N^2,\qquad dR=MN\,du,\qquad U=\frac M{R+ia\cos\theta}.
\]
Consequently $u>0$ covers precisely $R>M+\sqrt{M^2-a^2-q^2}$.
Writing
\[
 Z=dt_Q-a\sin^2\theta\,d\phi,\qquad
 H_\phi=(R^2+a^2)d\phi-a\,dt_Q ,
\]
we have $D=M^2/\Sigma_Q$, $\eta=D Z$ and
$d\phi+\omega\eta=H_\phi/\Sigma_Q$. Substitution gives
\begin{equation}\label{eq:KN}
 g=D^{-1}(A_0^{-1})^*g_0
 =-\frac{\Delta}{\Sigma_Q}Z^2
  +\frac{\Sigma_Q}{\Delta}dR^2+\Sigma_Q\,d\theta^2
  +\frac{\sin^2\theta}{\Sigma_Q}H_\phi^2 .
\end{equation}
Likewise $J_2=M^{-1}dR\wedge\eta+
iM\sin\theta\,d\theta\wedge(d\phi+\omega\eta)$ gives
\[
 \F=\beta(U/\bar U)J_2
   =\frac{q}{(R+ia\cos\theta)^2}
     \big[dR\wedge Z+i\sin\theta\,d\theta\wedge H_\phi\big].
\]
Its real part is $d(-qR Z/\Sigma_Q)$ by differentiation. For $q>0$
the original field is the real part after multiplying the displayed
self-dual form by $(Q_m+iQ_e)/(iq)$, the inverse of the initial phase.
For $q=0$ the field already vanishes. The spherical product and the
smooth form $\sin^2\theta\,d\phi$ give the regular axes.
Together with the full range of $R,t_Q$ this identifies the entire
exterior, with $T=\partial_{t_Q}$.

For the angular momentum, the angular shift on the physical
$t_Q$-slices is $-2Ma/R^3+O_1(R^{-4})$ by \eqref{eq:KN}.
With $k=\nabla n$ on tangent vectors, stationarity gives
$k_{R\phi}=-3Ma\sin^2\theta/R^2+O(R^{-3})$. The outward rotation
integral with factor $-1/(8\pi)$ is $Ma$, since
$\int_{S^2}\sin^2\theta\,d\Omega=8\pi/3$. Finally if $T|_S=0$, then
$X|_S=0$, so $\omega=0$ and the solution is Reissner--Nordstr\"om.
This proves Theorem~\ref{thm:main}.\nobreak\hfill$\square$

\section*{Disclosure}
OpenAI's GPT-6.3~Astra generated the mathematical content and exposition
of this paper.

\phantomsection

\end{document}